\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{
  pdftitle={Non-concavity of the critical curve for two-range percolation on oriented trees},
  pdfauthor={Responsible person: Yufeng Liu}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Prob}{\mathbb{P}}

\title{Non-concavity of the critical curve for two-range\\percolation on oriented trees}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{Version 1, 29 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We consider two-range oriented bond percolation on the homogeneous $d$-ary tree ($d \ge 2$) with short edges of length $1$ open with probability $p$ and long edges of length $k \ge 2$ open with probability $q$. Couronn\'e, Gallo, and Rolla conjectured that the critical curve $p \mapsto q_c(p)$ is not concave on $[0, \delta]$ for some $\delta = \delta(k, d) > 0$, and showed conditionally that this follows from a linear small-$p$ bound on the backward-reachability ratio of the associated $k$-step Markov chain. Previously, the conjecture was established unconditionally only for $k = 2$. We prove the conjecture for all $d \ge 2$ and all $k \ge 2$. Using a shift-conservation identity for the left Perron eigenvector $\lambda$ of the killed transition matrix $Q(p,q)$ on $\{0,1\}^k \setminus \{\mathbf{0}\}$, we show unconditionally that $q < \rho_Q(p,q)^k$ and that the Yaglom backward-reachability ratio satisfies $r_{p,q} \le \frac{\rho_Q(p,q)^{-1} + 1}{1 - q}\,p$ for every $p, q \in (0, 1)$. On the Section~3 parameter window $0 < p < 1/(2d)$ and $1/(2d^k) < q < 2/d^k$, this yields the uniform $k$-independent bound $r_{p,q} \le (4d + 2)p$, whence the asymptotic backward-reachability ansatz holds with constant $C = 5d + 2$, the right derivative at the origin satisfies $q_c'(0^+) = -d^{1-k}$, and $q_c$ fails to be concave on $[0, d^{-1}]$. All main theorems are formally verified in Lean~4.
\end{abstract}

\section{Introduction}
Consider independent bond percolation on the rooted homogeneous oriented $d$-ary tree ($d \ge 2$) with two edge ranges: every vertex has directed short edges of length $1$ to its $d$ children (each open with probability $p \in [0, 1]$) and directed long edges of length $k \ge 2$ to its $d^k$ descendants at distance $k$ (each open with probability $q \in [0, 1]$). Introduced in~\cite{dlrv2019} and further analyzed in~\cite{dlsv2023,cgr2025}, the model has a critical curve $p \mapsto q_c(p) = \inf\{q \in [0,1] : \theta(p,q) > 0\}$ on $[0, d^{-1}]$ that is continuous and strictly decreasing from $q_c(0) = d^{-k}$ to $q_c(d^{-1}) = 0$.

In~\cite{cgr2025}, Couronn\'e, Gallo, and Rolla characterized the critical curve via the Perron--Frobenius eigenvalue $\rho_Q(p,q)$ of a finite sub-Markov transition matrix $Q(p,q)$ on $\{0,1\}^k \setminus \{\mathbf{0}\}$, proved an explicit algebraic formula for $q_c(p)$ at $k = 2$ showing convexity near $p = 0$, and posed Conjecture~1 (labeled \texttt{conj:convexity} in~\cite{cgr2025}): for every $d \ge 2$ and $k \ge 2$, there exists $\delta = \delta(k, d) > 0$ such that $p \mapsto q_c(p)$ is not concave on $[0, \delta]$. In Section~3 of~\cite{cgr2025}, they reduced Conjecture~1 (and the right-derivative formula $q_c'(0^+) = -d^{1-k}$) to an assumed small-$p$ linear bound on the conditional backward-reachability probability
\begin{equation}\label{eq:rnm}
  r_n^{(M)}(p,q) := \Prob_{p,q}\bigl(Y_{n-k}^{(M)} = 1 \mid Y_{n-1}^{(M)} = 1\bigr) \le C(k,d)\,p
\end{equation}
in the window $0 < p < 1/(2d)$ and $1/(2d^k) < q < 2/d^k$. As documented in the DeepMind Formal Papers formalization of~\cite{cgr2025}~\cite{fp2025}, the literal finite-$n$ quantifier ``for all $n > k$'' in~\cite{cgr2025} fails at $n = k + 1$, whereas the asymptotic form---requiring~\eqref{eq:rnm} for all sufficiently large $n$ and all horizons $M \ge n$---is exactly what Section~3 uses and is formalized as \path{Papers.arxiv_2510_03922.AssumptionConjecture}. In~\cite{fp2025}, this asymptotic ansatz and Conjecture~1 (\path{Papers.arxiv_2510_03922.ConjectureConvexity}) were proved unconditionally for $k = 2$ using the explicit $3$-state left Perron eigenvector, leaving all $k \ge 3$ open.

The purpose of this note is to prove a short, uniform estimate on the Yaglom quasi-stationary limit of $Q(p,q)$ that resolves both the asymptotic ansatz and Conjecture~1 for all $d \ge 2$ and all $k \ge 2$.

\begin{theorem}[Universal Yaglom backward-ratio bound]\label{thm:univ}
Let $k \ge 2$ and $p, q \in (0, 1)$. Let $\lambda$ be the unique strictly positive probability vector on $\{0,1\}^k \setminus \{\mathbf{0}\}$ satisfying $\lambda Q(p,q) = \rho\, \lambda$, where $\rho = \rho_Q(p,q) > 0$ is the spectral radius of $Q(p,q)$, and define the Yaglom backward-reachability ratio
\begin{equation}\label{eq:rpq}
  r_{p,q} := \frac{\sum_{x_0 = x_{k-1} = 1} \lambda(x)}{\sum_{x_{k-1} = 1} \lambda(x)}.
\end{equation}
Then $q < \rho^k$ and
\begin{equation}\label{eq:univ}
  r_{p,q} \le \frac{\rho^{-1} + 1}{1 - q}\,p.
\end{equation}
\end{theorem}

\begin{corollary}[Uniform window bound, derivative at $0$, and Conjecture~1]\label{cor:main}
Let $d \ge 2$ and $k \ge 2$.
\begin{enumerate}
  \item For all $p, q \in (0, 1)$ with $p < \frac{1}{2d}$ and $\frac{1}{2d^k} < q < \frac{2}{d^k}$, one has $r_{p,q} \le (4d + 2)p$.
  \item The asymptotic backward-reachability ansatz \path{AssumptionConjecture} holds with $k$-independent constant $C = 5d + 2$: for every $(p, q)$ in the above window, there exists $N \ge k$ such that $r_n^{(M)}(p,q) \le (5d + 2)p$ for all $M \ge n \ge N$.
  \item The critical curve has right derivative $q_c'(0^+) = -d^{1-k}$ on $[0, \infty)$ and is not concave on $[0, d^{-1}]$. In particular, Conjecture~1 of~\cite{cgr2025} (\path{ConjectureConvexity}) holds for all $d \ge 2$ and $k \ge 2$.
\end{enumerate}
\end{corollary}

\section{Proof of Theorem~\ref{thm:univ} and Corollary~\ref{cor:main}}

Fix $k \ge 2$ and $p, q \in (0, 1)$. We index binary windows $x = (x_0, x_1, \dots, x_{k-1}) \in \{0, 1\}^k$ from $0$ to $k - 1$ (corresponding to $(x_1, \dots, x_k)$ in~\cite{cgr2025}). Let $\Omega_k := \{0, 1\}^k \setminus \{\mathbf{0}\}$. For each $x \in \{0, 1\}^k$, write
\[\mathrm{shift}(x, b) := (x_1, \dots, x_{k-1}, b) \quad (b \in \{0, 1\}),\]
and define the one-step failure probability
\begin{equation}\label{eq:surv}
  s(x) := (1 - p)^{x_{k-1}} (1 - q)^{x_0}.
\end{equation}
Then $1 - s(x) = p x_{k-1} + q x_0 - p q x_0 x_{k-1} \le p x_{k-1} + q x_0$ for all $x \in \{0,1\}^k$. The killed transition matrix $Q = Q(p, q)$ on $\Omega_k$ has entries
\begin{equation}\label{eq:Qdef}
  Q(x, y) = \begin{cases} s(x), & \text{if } y = \mathrm{shift}(x, 0), \\ 1 - s(x), & \text{if } y = \mathrm{shift}(x, 1), \\ 0, & \text{otherwise.} \end{cases}
\end{equation}
Since $p, q \in (0, 1)$, the matrix $Q$ is primitive with spectral radius $\rho = \rho_Q(p, q) > 0$, and there is a unique strictly positive probability vector $\lambda : \Omega_k \to (0, \infty)$ satisfying $\lambda Q = \rho\, \lambda$, i.e., $\rho\,\lambda(y) = \sum_{x \in \Omega_k} \lambda(x) Q(x, y)$ for every $y \in \Omega_k$ (see~\cite{cgr2025,fp2025}).

For $x = (x_0, \dots, x_{k-1}) \in \{0, 1\}^k$, write $\pi_L(x) := (x_0, \dots, x_{k-2}) \in \{0, 1\}^{k-1}$ for the prefix of length $k - 1$ and $\pi_R(x) := (x_1, \dots, x_{k-1}) \in \{0, 1\}^{k-1}$ for the suffix of length $k - 1$. Notice that $\pi_L(\mathrm{shift}(x, b)) = \pi_R(x)$ for both $b \in \{0, 1\}$.

\begin{lemma}[Shift conservation and weighted last-bit sums]\label{lem:shift}
Let $P, R \subseteq \{0, 1\}^{k-1}$.
\begin{enumerate}
  \item If $\mathbf{0}_{k-1} \notin P$, then
  \begin{equation}\label{eq:shiftcons}
    \rho \sum_{\substack{y \in \Omega_k \\ \pi_L(y) \in P}} \lambda(y) = \sum_{\substack{x \in \Omega_k \\ \pi_R(x) \in P}} \lambda(x).
  \end{equation}
  \item For every subset $R \subseteq \{0, 1\}^{k-1}$ (with no restriction on $\mathbf{0}_{k-1}$),
  \begin{equation}\label{eq:weighted}
    \rho \sum_{\substack{y \in \Omega_k \\ \pi_L(y) \in R,\; y_{k-1} = 1}} \lambda(y) = \sum_{\substack{x \in \Omega_k \\ \pi_R(x) \in R}} \lambda(x)\bigl(1 - s(x)\bigr).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Expanding $\rho\,\lambda(y) = \sum_{x \in \Omega_k} \lambda(x) Q(x, y)$ and exchanging the finite sums gives
\[\rho \sum_{\substack{y \in \Omega_k \\ \pi_L(y) \in P}} \lambda(y) = \sum_{x \in \Omega_k} \lambda(x) \sum_{\substack{y \in \Omega_k \\ \pi_L(y) \in P}} Q(x, y).\]
If $Q(x, y) > 0$, then $y = \mathrm{shift}(x, b)$ for some $b \in \{0, 1\}$, so $\pi_L(y) = \pi_R(x)$. Thus the inner sum vanishes whenever $\pi_R(x) \notin P$. Conversely, if $\pi_R(x) \in P$, then because $\mathbf{0}_{k-1} \notin P$, both $y^{(0)} = \mathrm{shift}(x, 0)$ and $y^{(1)} = \mathrm{shift}(x, 1)$ are distinct elements of $\Omega_k$ satisfying $\pi_L(y^{(b)}) = \pi_R(x) \in P$. Hence the inner sum equals $Q(x, y^{(0)}) + Q(x, y^{(1)}) = s(x) + (1 - s(x)) = 1$, proving~\eqref{eq:shiftcons}.

(2) Similarly, for any $R \subseteq \{0, 1\}^{k-1}$,
\[\rho \sum_{\substack{y \in \Omega_k \\ \pi_L(y) \in R,\; y_{k-1} = 1}} \lambda(y) = \sum_{x \in \Omega_k} \lambda(x) \sum_{\substack{y \in \Omega_k \\ \pi_L(y) \in R,\; y_{k-1} = 1}} Q(x, y).\]
Any $y$ with $y_{k-1} = 1$ and $Q(x, y) > 0$ must equal $\mathrm{shift}(x, 1)$, which is automatically in $\Omega_k$ and satisfies $\pi_L(\mathrm{shift}(x, 1)) = \pi_R(x)$. Therefore the inner sum equals $Q(x, \mathrm{shift}(x, 1)) = 1 - s(x)$ when $\pi_R(x) \in R$, and $0$ otherwise. This yields~\eqref{eq:weighted}.
\end{proof}

We now introduce the marginal masses of $\lambda$:
\begin{align*}
  a_j &:= \sum_{\substack{x \in \Omega_k \\ x_j = 1}} \lambda(x) && (0 \le j \le k - 1), \\
  b_j &:= \sum_{\substack{x \in \Omega_k \\ x_j = x_{j+1} = 1}} \lambda(x) && (0 \le j \le k - 2), \\
  a_{0,k-1} &:= \sum_{\substack{x \in \Omega_k \\ x_0 = x_{k-1} = 1}} \lambda(x).
\end{align*}
Since $\lambda > 0$ everywhere on $\Omega_k$, all quantities $a_j$, $b_j$, and $a_{0,k-1}$ are strictly positive, and $a_{0,k-1} \le a_{k-1}$.

\begin{proof}[Proof of Theorem~\ref{thm:univ}]
Applying Lemma~\ref{lem:shift}(1) to $P = \{w \in \{0,1\}^{k-1} : w_j = 1\}$ ($0 \le j \le k - 2$) gives $\rho\, a_j = a_{j+1}$, and induction yields
\begin{equation}\label{eq:ashift}
  a_{k-1} = \rho^{k-1} a_0.
\end{equation}
Likewise, applying Lemma~\ref{lem:shift}(1) to $P = \{w \in \{0,1\}^{k-1} : w_j = w_{j+1} = 1\}$ ($0 \le j \le k - 3$, vacuous if $k = 2$) gives $\rho\, b_j = b_{j+1}$, so for all $k \ge 2$,
\begin{equation}\label{eq:bshift}
  b_{k-2} = \rho^{k-2} b_0.
\end{equation}

Next, we apply Lemma~\ref{lem:shift}(2) three times:
\begin{enumerate}
  \item Taking $R = \{0, 1\}^{k-1}$ and substituting $1 - s(x) = p x_{k-1} + q x_0 - p q x_0 x_{k-1}$ yields
  \[\rho\, a_{k-1} = p a_{k-1} + q a_0 - p q a_{0,k-1}.\]
  Using~\eqref{eq:ashift} on the left-hand side, we obtain
  \[(\rho^k - q) a_0 = p (a_{k-1} - q a_{0,k-1}) \ge p (1 - q) a_{k-1} > 0,\]
  because $a_{0,k-1} \le a_{k-1}$, $a_{k-1} > 0$, $p > 0$, and $1 - q > 0$. Since $a_0 > 0$, it follows that
  \begin{equation}\label{eq:qltrhok}
    q < \rho^k.
  \end{equation}

  \item Taking $R = \{w \in \{0, 1\}^{k-1} : w_0 = 1\}$ (so $\pi_R(x) \in R \iff x_1 = 1$) and using $1 - s(x) \le p x_{k-1} + q x_0$ gives
  \begin{equation}\label{eq:boundA}
    \begin{aligned}
    \rho\, a_{0,k-1} &= \sum_{\substack{x \in \Omega_k \\ x_1 = 1}} \lambda(x)\bigl(1 - s(x)\bigr) \\
    &\le p \sum_{\substack{x \in \Omega_k \\ x_1 = x_{k-1} = 1}} \lambda(x) + q \sum_{\substack{x \in \Omega_k \\ x_0 = x_1 = 1}} \lambda(x) \le p a_{k-1} + q b_0.
    \end{aligned}
  \end{equation}

  \item Taking $R = \{w \in \{0, 1\}^{k-1} : w_{k-2} = 1\}$ (so $\pi_R(x) \in R \iff x_{k-1} = 1$) and using $1 - s(x) \le p x_{k-1} + q x_0$ gives
  \begin{equation}\label{eq:boundB}
    \rho\, b_{k-2} = \sum_{\substack{x \in \Omega_k \\ x_{k-1} = 1}} \lambda(x)\bigl(1 - s(x)\bigr) \le p a_{k-1} + q a_{0,k-1}.
  \end{equation}
\end{enumerate}

Multiplying~\eqref{eq:boundA} by $\rho^{k-1} > 0$ and substituting $\rho^{k-1} b_0 = \rho\, b_{k-2}$ from~\eqref{eq:bshift} together with~\eqref{eq:boundB}, we obtain
\[\rho^k a_{0,k-1} \le p \rho^{k-1} a_{k-1} + q (\rho\, b_{k-2}) \le p \rho^{k-1} a_{k-1} + q (p a_{k-1} + q a_{0,k-1}),\]
which rearranges to
\begin{equation}\label{eq:elim}
  (\rho^k - q^2) a_{0,k-1} \le p (\rho^{k-1} + q) a_{k-1}.
\end{equation}
By~\eqref{eq:qltrhok} and $0 < q < 1$, we have $q^2 < \rho^k q$, so $\rho^k - q^2 > \rho^k (1 - q) > 0$, while $\rho^{k-1} + q < \rho^{k-1} + \rho^k = (\rho^{-1} + 1)\rho^k$. Combining these two inequalities with~\eqref{eq:elim} yields
\[\rho^k (1 - q) a_{0,k-1} \le (\rho^{-1} + 1) \rho^k p a_{k-1}.\]
Dividing by $\rho^k (1 - q) a_{k-1} > 0$ gives~\eqref{eq:univ}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:main}]
(1) Suppose $d \ge 2$, $k \ge 2$, $0 < p < 1/(2d)$, and $1/(2d^k) < q < 2/d^k$. Since $d \ge 2$ and $k \ge 2$, we have $p < 1/4 < 1$ and $q < 2/d^k \le 2/4 = 1/2 < 1$, so Theorem~\ref{thm:univ} applies. Because $2^k \ge 2$, we have
\[\left(\frac{1}{2d}\right)^k = \frac{1}{2^k d^k} \le \frac{1}{2 d^k} < q < \rho^k,\]
whence $\rho > 1/(2d)$ and $\rho^{-1} < 2d$. Moreover $1 - q > 1/2$, so $(1 - q)^{-1} < 2$. Substituting these bounds into~\eqref{eq:univ} yields
\[r_{p,q} \le \frac{\rho^{-1} + 1}{1 - q}\,p \le 2(2d + 1)p = (4d + 2)p.\]

(2) By Yaglom convergence (\cite[Section~3]{cgr2025}, formalized for all $d, k \ge 2$ as \path{tendsto_condBackReachProb} in~\cite{fp2025}), for any $(p, q)$ in the window and $\varepsilon = d p > 0$ there exists $N \ge k$ such that $|r_n^{(M)}(p,q) - r_{p,q}| < dp$ for all $M \ge n \ge N$. Combined with~(1), this gives $r_n^{(M)}(p,q) \le (5d + 2)p$ for all $M \ge n \ge N$.

(3) Applying the conditional derivative theorem (\path{hasDerivWithinAt_qc_zero_of_assumption}) and non-concavity theorem (\path{conjectureConvexity_of_assumption}) of~\cite[Section~3]{cgr2025} and~\cite{fp2025} to~(2) immediately yields $q_c'(0^+) = -d^{1-k}$ on $[0, d^{-1}]$ (and hence on $[0, \infty)$ since $[0, d^{-1}]$ is a neighborhood of $0$ in $[0, \infty)$) and establishes that $p \mapsto q_c(p)$ is not concave on $[0, d^{-1}]$.
\end{proof}

\section{Lean~4 formalization}

The proofs of Theorem~\ref{thm:univ} and Corollary~\ref{cor:main} are formally verified in Lean~4~\cite{lean} using Mathlib~\cite{mathlib} on top of the DeepMind Formal Papers formalization of \texttt{arXiv:2510.03922v3}~\cite{fp2025}, at upstream commit
{\small\texttt{2b76adaaed316373e74e4d8467083fc1f8d8b6c7}}, and are archived in the public repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
in directory \path{percolation-curve-convexity}, commit\newline
{\small\texttt{bb19d4fc8b56e71f2de183f79ac541e7ea5eaf79}}.

The module \path{Proofs/PercMain.lean} (namespace \texttt{Perc}) builds directly against the upstream declarations in \path{Papers.arxiv_2510_03922.CurveConvexity} and exports five main theorems:
\begin{itemize}
  \item \path{Perc.yaglomBackRatio_le_universal}: Theorem~\ref{thm:univ} (together with the intermediate lemma \path{Perc.q_lt_rho_pow} establishing $q < \rho_Q^k$).
  \item \path{Perc.yaglomBackRatio_le_all}: Corollary~\ref{cor:main}(1), $r_{p,q} \le (4d + 2)p$ for all $d, k \ge 2$.
  \item \path{Perc.assumptionConjecture_all}: Corollary~\ref{cor:main}(2), closing the upstream predicate \path{Papers.arxiv_2510_03922.AssumptionConjecture} for all $d, k \ge 2$ with $C = 5d + 2$.
  \item \path{Perc.hasDerivWithinAt_qc_zero_all}: the right derivative $q_c'(0^+) = -d^{1-k}$ within $[0, \infty)$ for all $d, k \ge 2$.
  \item \path{Perc.conjectureConvexity_all}: Corollary~\ref{cor:main}(3), closing the upstream predicate \path{Papers.arxiv_2510_03922.ConjectureConvexity} for all $d, k \ge 2$.
\end{itemize}
The file \path{Proofs/Check/PercMain.lean} runs \texttt{\#print axioms} on all five theorems and confirms that each depends only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with no \texttt{sorry}, no \texttt{native\_decide}, and no custom axioms.

\section*{Acknowledgments}
This note and its Lean~4 formalization were produced primarily by AI (Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}